\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[letterpaper,textwidth=6.10in,textheight=9.00in,centering,headsep=17pt]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{15,61,103}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Detecting outer automorphisms of geometric fundamental groups by Berkovich fiber counts},
 pdfauthor={Keiho Matsumoto},pdfsubject={Arithmetic geometry}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbf{Q}}
\newcommand{\Z}{\mathbf{Z}}
\newcommand{\F}{\mathbf{F}}
\newcommand{\PP}{\mathbf{P}}
\newcommand{\Cp}{\mathbf{C}_p}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Xb}{\overline{X}}
\newcommand{\Yb}{\overline{Y}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\GT}{\mathrm{GT}}
\newcommand{\GTt}{\GT^{\mathrm{tp}}_p}
\newcommand{\Gp}{G_{\Q_p}}
\newcommand{\et}{\text{\'et}}
\newcommand{\pet}{\text{pro\'et}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\ad}{\mathrm{ad}}
\newcommand{\temp}{\mathrm{temp}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\dlog}{\dd\!\log}
\newcommand{\HT}{\operatorname{HT}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\Hom}{\operatorname{Hom}}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\im}{im}
\newcommand{\tripod}{\PP^1_C\setminus\{0,1,\infty\}}
\title[Berkovich fiber counts and rigidity]{Detecting outer automorphisms of geometric\\ fundamental groups by Berkovich fiber counts}
\author{Keiho Matsumoto}
\address{Department of Mathematics, School of Science, The University of Osaka, Japan}
\urladdr{https://keihomatsumoto.github.io/}
\date{January 6, 2027}
\subjclass[2020]{Primary 14H30, 14G22. Secondary 14F30}
\keywords{Berkovich curve, Hodge--Tate differential, tempered fundamental group}
\begin{document}
\begin{abstract}
Let $X$ be a hyperbolic curve over $\mathbf C_p$.  Every nontrivial
outer automorphism of its geometric fundamental group can be detected
on a single tower of connected covers.  Over a fixed characteristic
cover of $X$ the tower is cyclic of degree $p^n$.  At Gauss points
of radius $p^{-2n/3}$ about a fixed center, the original covers have
at least $p^n$ points in the fiber for all sufficiently large $n$,
whereas the transported covers have $O(p^{2n/3})$.  The proof recovers
vanishing orders of Hodge--Tate differentials by integer division of
fiber counts and compares pencils of such differentials.  On the
thrice-punctured line this gives a proof of the local
Grothendieck--Teichm\"uller equality using results of Lepage and
Tsujimura, independently of the global conjecture.
\end{abstract}
\maketitle

\section{Introduction}

Fix a prime $p$ and put $C=\Cp$, with $|p|=p^{-1}$.
Let $X$ be a smooth connected algebraic curve of finite type over
$C$.  For a finite \'etale cover $S\to X$ write
\[
 N_S(\xi)=\#\{s\in S^{\an}:s\mapsto\xi\},\qquad \xi\in X^{\an},
\]
where the superscript denotes Berkovich analytification.
At classical points this number is the degree of the cover.  At
other points it counts the field factors of the finite \'etale
algebra over the completed residue field $\HH(\xi)$, each with
weight one.  Can these integers distinguish two actions on covers
without identifying any of the sheets?

Write $\Gamma_X=\pi_1^{\et}(X)$ with a fixed geometric base point.
Group automorphisms are continuous with continuous inverse.  For
$\alpha\in\Aut(\Gamma_X)$ let $S^\alpha$ correspond to the finite
$\Gamma_X$-set of $S$ with action precomposed by $\alpha^{-1}$.
Thus an open subgroup $H$ goes to $\alpha(H)$.  A connected cover is
\emph{characteristic} if $H$ is characteristic.  Write
$\Xb$ for the smooth proper compactification of $X$.  We call $X$
hyperbolic if $2g(\Xb)-2+\#(\Xb\setminus X)>0$.

\begin{theorem}[Separation by one tower]\label{thm:rigidity}
Suppose $X$ is hyperbolic and $\alpha$ is not inner.  There exist a
finite \'etale characteristic cover $f:Y\to X$, a compatible tower
of connected cyclic \'etale covers $S_n\to Y$ of degree $p^n$, and
a point $x\in X(C)$ with the following property.  In any fixed local
parameter at $x$ let $\xi_n$ be the Gauss point of radius $p^{-2n/3}$.
For the composite covers of $X$ one has, as $n\to\infty$,
\begin{equation}\label{eq:gap}
 N_{S_n}(\xi_n)\ge p^n\quad\text{for all sufficiently large }n,
 \qquad N_{S_n^\alpha}(\xi_n)=O(p^{2n/3}).
\end{equation}
The cover $Y$ may be taken from any prescribed cofinal family of
characteristic covers.
\end{theorem}

It follows that $\alpha$ is inner if and only if $N_{S^\alpha}(\xi)=N_S(\xi)$
for every connected finite \'etale cover $S$ and every type~$2$ point $\xi$.
Indeed, inner automorphisms preserve isomorphism classes of covers,
and each $\xi_n$ in \eqref{eq:gap} has type~$2$.

\newpage
The following one-sided test also suffices.  For each tower, center and choice of parameter
as above, require
\begin{equation}\label{eq:test}
       N_{S_n}(\xi_n)\ge p^n\quad\Longrightarrow\quad
       N_{S_n^\alpha}(\xi_n)\ge p^n
\end{equation}
at arbitrarily large levels.  The levels may depend on all the data.
The cyclicity in the theorem is over $Y$.  The composites over $X$
need not be Galois.

\subsection{How the counts detect zeros}
Let $c\in H^1_{\et}(Y,\Z_p(1))$, let $S_n(c)$ be the torsor of
$c\bmod p^n$ and let $\omega_c$ be its Hodge--Tate differential.
Proposition~\ref{prop:count} gives, for all sufficiently large $n$,
\begin{equation}\label{eq:intro}
 \left\lfloor\frac{N_{S_n(c)}(\xi_n)}{p^n}\right\rfloor
 =\#\{y\in f^{-1}(x):\omega_c(y)=0\}.
\end{equation}
The sheets through zeros split completely at these radii.  The
other sheets together contribute fewer than $p^n$ points.  This
explains both the integer part and the direction of \eqref{eq:test}.
Varying the radii recovers all vanishing orders with multiplicity.

Lepage related splitting radii in Kummer towers to the first
nonconstant term of an analytic unit and compared orders of logarithmic
differentials on Tate uniformizations \cite[Proposition 2.4 and Lemma 4.3]{L}.
His later work \cite[Propositions 1.3 and 4.1]{L2} relates splitting
at a Gauss point to bounds on a Hodge--Tate differential.
See also \cite{L3} on recovering tropicalizations of these differentials.
We estimate the contribution of partial splitting before summing
over a classical fiber.  This removes any need to match sheets.
For a characteristic cover, the resulting implication for zeros
of the pencils $\omega_c-b\omega_d$ forces the action on their span
to agree with a single deck transformation up to a scalar.
Faithfulness on regular differentials then detects the action on
the corresponding finite quotient of $\Gamma_X$.

\subsection{The arithmetic application}
Fix an embedding $\Qb\hookrightarrow C$.  Let $U=\tripod$ and
$\Pi_U=\pi_1^{\temp}(U^{\an})$ be its geometric tempered fundamental
group.  We write $\GT$ for the profinite Grothendieck--Teichm\"uller
group.  Following Tsujimura \cite[Definition 2.1]{T}, set
\[
 \GTt=\GT\cap\Out(\Pi_U)\ \subseteq\ \Out(\Gamma_U).
\]
Here the map on outer automorphism groups is induced by profinite
completion.  The embedding above fixes the local Galois subgroup
$\Gp\subset G_{\Q}\subseteq\GT$.

\begin{theorem}\label{thm:gt}
For every prime $p$, the inclusion $\Gp\subseteq\GTt$ is an equality.
In particular, Andr\'e's local Grothendieck--Teichm\"uller group is
$\Gp$.
\end{theorem}

Andr\'e \cite[Definition 8.6.3]{A} defines a subgroup using the tower
of tempered fundamental groups of the spaces $M_{0,r}$ and takes
its closure in the corresponding profinite outer group.  We denote the
subgroup by $A_p$ and its closure by $\overline{A_p}$ to distinguish
the two groups.  In this notation his
Theorem~8.7.1 gives $\overline{A_p}\cap G_{\Q}=\Gp$.
The inclusions and closedness in \cite[Remarks 2.1.1--2.1.3]{T} give
\begin{equation}\label{eq:inclusions}
 \Gp\subseteq A_p\subseteq\overline{A_p}\subseteq\GTt .
\end{equation}
Thus the conclusion applies to both versions.

\subsection{The global conjecture and the local proof}
The natural Ihara embedding $\rho_I:G_{\Q}\hookrightarrow\GT$
uses the Galois action on the tripod.  Its surjectivity would give
Theorem~\ref{thm:gt} immediately.  Indeed, inside
$\Out(\Gamma_U)$ one would have
\[
 \GTt=\rho_I(G_{\Q})\cap\Out(\Pi_U)=\Gp,
\]
where the last equality is Andr\'e's intersection theorem
\cite[Theorem 7.2.1]{A}.  Andr\'e also records the implication
for his tower groups in \cite[Corollary 8.7.2]{A}.

This distinction between an abstract isomorphism and the image of
the specified homomorphism matters for the recent Lean work
\cite{GLN}.  The author of \cite{J} argues that the
\texttt{galoisGroup} clause of \texttt{IharaIsomorphism} is equivalent to
surjectivity of $\rho_I$.  See also \cite[p.~11]{AL} for a
change-of-marking argument.  In that argument the two images are
nested and conjugate.  They have the same order on each finite
characteristic quotient, hence the same image there.  Compactness
then gives equality of the closed subgroups.  These comparisons
concern the global conjecture.  We use neither the formal result
nor its identification with the classical statement.

Mochizuki and Tsujimura have stated the local equality in
\cite[Theorem G and Theorem 4.29]{MT}.  Their announcement motivated
this work.  The authors announced substantial revisions in progress on
4 January 2027.  We make no claim of priority for the equality.
Our proof in Section~\ref{sec:gt} starts with Tsujimura's retraction
$\theta:\GTt\to\Gp$ and the diagram for adding a marked point
\cite[Corollaries 2.3 and 2.4]{T}.  Using Lepage's recognition of
decomposition groups and the covers $v^\ell=t-a$ for $\ell\ne p$,
we show that $\ker\theta$ preserves the counts at every type~$2$
point of $U$.  Theorem~\ref{thm:rigidity} then gives $\ker\theta=1$.
This proof is independent of \cite{MT}.

\section{Vanishing orders from Kummer towers}\label{sec:local}

\subsection{Differentials attached to characters}
Let $Y$ be a curve, and write $E=\Yb\setminus Y$ with its reduced
structure.  Set
\[
 \Lambda_Y=H^1_{\et}(Y,\Z_p(1))
   =\Hom_{\mathrm{cont}}(\Gamma_Y,\Z_p(1)).
\]
This is a free $\Z_p$-module of finite rank by the characteristic-zero
presentation of the geometric fundamental group.  The coefficients
are constant over $C$.  We retain the twist for the Kummer map.

We use the adic analytification $Y^{\ad}$ to define the differential,
and the corresponding Berkovich space to count points.  Analytic
functions, differentials and finite \'etale maps on affinoid domains
are described by the same affinoid algebras in both settings.  Let
$\nu:Y^{\ad}_{\pet}\to Y^{\ad}_{\et}$ be the natural projection.
Define $\omega_c=\HT_Y(c)$ by the composite
\begin{equation}\label{eq:ht}
\begin{split}
 \Lambda_Y &\longrightarrow
 H^1_{\pet}(Y^{\ad},\widehat{\Z}_p(1))
 \longrightarrow H^1_{\pet}(Y^{\ad},\widehat{\cO}(1))\\
 &\longrightarrow H^0(Y^{\ad}_{\et},R^1\nu_*\widehat{\cO}(1))
 \ \simeq\ H^0(Y^{\ad},\Omega^1).
\end{split}
\end{equation}
The first map uses the inverse system of analytified torsors of $c$.
Its limit is a torsor under $\varprojlim_n\mu_{p^n}$ on the
pro-\'etale site, trivialized on the tower itself.  The last arrow
before the isomorphism is the Leray edge map.  We use the normalization
in which a Kummer class of a unit $u$ maps to $\dlog u$
\cite[Proposition 3.23 and Lemma 3.24]{S}.  In particular
\eqref{eq:ht} commutes with pullback under analytic maps.

\begin{lemma}\label{lem:unit}
Let $D_R\subset Y^{\an}$ be a closed coordinate disk with parameter
$z$ and center $z=0$.  Use radii in $|C^\times|$.
For $0<r<R$ and $c\in\Lambda_Y$ there is a unit $u$ on $D_r$,
with $u(0)=1$, such that the torsors of $c$ on $D_r$ are given
compatibly by $w^{p^n}=u$ for all $n\ge1$.  In particular,
$\omega_c|_{D_r}=\dlog u$.
\end{lemma}

\begin{proof}
We recall the argument of \cite[proof of Proposition 1.3]{L2}.
The one-variable Tate algebra is a principal ideal domain, so
$\Pic(D_R)=0$.  By the Kummer sequence choose units $u_n$ representing
the torsors at level $n$ on $D_R$.  Since $C$ is algebraically closed
we can normalize $u_n(0)=1$.  Compatibility yields
$u_{n+1}/u_n=v_n^{p^n}$ with $v_n(0)=1$.
The unit criterion in the Tate algebra gives
$\norm{v_n-1}_r\le r/R<1$ for the Gauss norm at radius $r$.
If $\norm{v-1}_r\le s<1$, then
\[
 \norm{v^p-1}_r\le\max\{p^{-1}s,s^p\}.
\]
Iterating this bound starting at $r/R$ gives a sequence tending
to zero, uniformly in the choice of $v_n$.  Consequently $u_n$
converges to a unit $u$ on $D_r$ and, for every $n$,
\[
 \frac{u}{u_n}=
 \left(\prod_{k\ge n} v_k^{p^{k-n}}\right)^{p^n}.
\]
The isomorphisms at successive levels can be made compatible.
Indeed their discrepancy at level $n$ is a constant in $\mu_{p^n}(C)$
since the disk is connected, and it can be lifted to
$\mu_{p^{n+1}}(C)$.  The assertion about $\omega_c$ follows from
\eqref{eq:ht}.
\end{proof}

\begin{lemma}\label{lem:span}
The $C$-span $W_Y$ of the differentials $\omega_c$ satisfies
\[
 H^0(\Yb,\Omega^1_{\Yb})\ \subseteq\ W_Y\
       \subseteq\ H^0(\Yb,\Omega^1_{\Yb}(E)).
\]
\end{lemma}
\begin{proof}
For the second inclusion, take a parameter $w$ centered at a point of
$E$ and write $\omega_c=A(w)\,\dd w$ on the punctured disk.
At a classical point $w_0$ with $|w_0|=s$, take any two radii
$r<R<s$. Apply Lemma~\ref{lem:unit} with center $w_0$.
The linear coefficient of the normalized unit has absolute value
at most $1/r$, so $|A(w_0)|\le1/r$.  Letting $r$ tend to $s$ gives
$|w_0 A(w_0)|\le1$.  The Laurent expansion of $wA(w)$ therefore
has no negative terms.  Indeed its Gauss norm is at most one on
each circle of radius in $|C^\times|$, by the maximum principle,
and these radii approach zero.  The resulting differential with
at most simple poles is algebraic by proper GAGA.

For the first inclusion apply the Hodge--Tate spectral sequence to
$\Yb$ \cite[Theorem 3.20 and its proof]{S}.  After twisting by $(1)$
the degree-one edge map
\[
 H^1_{\et}(\Yb,\Z_p(1))\otimes_{\Z_p} C
        \longrightarrow H^0(\Yb,\Omega^1_{\Yb})
\]
is surjective.  The only possible outgoing differential from
$E_2^{0,1}$ has target $H^2(\Yb,\cO_{\Yb})(1)=0$.  Here we use
proper \'etale comparison and the construction \eqref{eq:ht}
on the compactification.  Restriction to $Y$ proves the claim.
\end{proof}

\subsection{Counting the field factors}
Let $f:Y\to X$ be a connected finite \'etale cover.  Write $S_n(c)$
for the torsor over $Y$ of $c\bmod p^n$ and use the composite map
to $X$ in the notation $N_{S_n(c)}$.  For a classical point $x$
of $X$, choose a parameter $z$ at $x$ vanishing there.  For positive
rational $\delta$ and sufficiently large $n$, let $\xi_{n,\delta}$
denote the Gauss point of radius $p^{-\delta n}$ in this coordinate.
It is a point of type~$2$ since $|C^\times|=p^{\Q}$.

\begin{proposition}[Vanishing orders in a fiber]\label{prop:count}
Fix an integer $m\ge1$ and a rational $\delta$ with
$1/(m+1)<\delta<1/m$.  Set
\[
 V_m(c,x)=\#\{y\in f^{-1}(x):\ord_y(\omega_c)\ge m\},
 \qquad \ord_y(0)=+\infty .
\]
For all sufficiently large $n$, with $N_n=N_{S_n(c)}(\xi_{n,\delta})$,
\begin{equation}\label{eq:count}
 N_n=p^n V_m(c,x)+R_n,\qquad 0\le R_n\le Kp^{\delta mn}
\end{equation}
for a constant $K$ independent of $n$.  Consequently
\[
 \left\lfloor N_n/p^n\right\rfloor=V_m(c,x)
 \quad(n\gg0),\qquad
 \lim_{n\to\infty}N_n/p^n=V_m(c,x).
\]
\end{proposition}
\begin{proof}
On a sufficiently small closed disk about $x$, $f$ is a disjoint
union of isomorphisms.  Indeed the analytic inverse function theorem
gives disjoint local sections through the points above $x$, and
their number exhausts the degree.  On each sheet use the coordinate
$z$ and shrink once more to apply Lemma~\ref{lem:unit}.  We compute the
contribution of the sheet through $y$ using
\[
 u=1+\sum_{i\ge1}a_i z^i,\qquad \omega_c=\frac{u'}{u}\,\dd z.
\]
Put $r_n=p^{-\delta n}$ and $L_n=\HH(\xi_{n,\delta})$.  This field
is the completion of $C(z)$ for the Gauss norm of radius $r_n$.
Let $k_n$ be the largest integer $k\in[0,n]$ for which
$u\in(L_n^\times)^{p^k}$.

The number of points on this sheet above $\xi_{n,\delta}$ is
$p^{k_n}$.  To see this, choose $w$ with $w^{p^n}=u$.
Since $L_n$ contains $\mu_{p^n}$, the action on $w$ is by a
character with image of some order $p^h$.  Then
$w^{p^h}\in L_n$, so $k_n\ge n-h$.  Conversely, if $u=v^{p^k}$
in $L_n$, then $w^{p^{n-k}}/v\in\mu_{p^k}(L_n)$ and $h\le n-k$.
Thus $h=n-k_n$.  The roots form $p^{k_n}$ Galois orbits, one for
each field factor.

Suppose first that $\ord_y(\omega_c)<m$.  If $j$ is the first
positive index with $a_j\ne0$, then $j=\ord_y(\omega_c)+1\le m$.
The derivation $\dd/\dd z$ extends continuously to $L_n$ with
operator norm at most $r_n^{-1}$.  This follows first for polynomials
from the Gauss norm, then for quotients by multiplicativity and
the quotient rule.  Write $u=v^{p^{k_n}}$ in $L_n$.  As
$\norm{u}_{r_n}=1$ for large $n$,
\[
 |j a_j|r_n^{j-1}
 \le \norm{u'/u}_{r_n}
 =p^{-k_n}\norm{v'/v}_{r_n}\le p^{-k_n}r_n^{-1}.
\]
This is the splitting estimate of \cite[Proposition 4.1]{L2}
at the last split level, expressed here using the derivation on $L_n$.
In particular
\[
 0\le p^{k_n-n}\le |j a_j|^{-1}p^{-n(1-\delta j)}
 \longrightarrow 0 .
\]
The factor $|j|$ causes no difficulty even when $p$ divides $j$.

If $\ord_y(\omega_c)\ge m$, the coefficients $a_1,\ldots,a_m$ vanish
since the characteristic is zero.  We obtain
\[
 \norm{u-1}_{r_n}=O(r_n^{m+1}),\qquad
 \norm{p^{-n}\log u}_{r_n}=O(p^{n(1-\delta(m+1))})\longrightarrow0.
\]
For large $n$ the latter norm is strictly less than $p^{-1/(p-1)}$.
Then $\exp(p^{-n}\log u)$ is a $p^n$-th root of $u$ in $L_n$,
so $k_n=n$.  This includes the constant unit $u=1$.
These sheets contribute exactly $p^n V_m(c,x)$.
For the remaining sheets take
\[
 K=\sum_{\ord_y(\omega_c)<m}|j_y a_{j_y}(y)|^{-1},
\]
where $j_y$ and $a_{j_y}(y)$ refer to the expansion on the sheet
through $y\in f^{-1}(x)$.  The derivative bound gives
\eqref{eq:count}.  Since $\delta m<1$, eventually $0\le R_n<p^n$,
which proves both assertions.
\end{proof}

\begin{remark}
Taking $m=1$ and $\delta=2/3$ gives \eqref{eq:intro}.
With $V_0=\deg f$, the number of occurrences of order $m\ge0$
is $V_m-V_{m+1}$.  The eventual value of $V_m$ as $m\to\infty$
counts the occurrences of infinite order.  For this reconstruction
one may take $\delta=2/(2m+1)$ at each positive $m$.
The starting level in \eqref{eq:count} can depend on the character,
center, coordinate and window.
\end{remark}

\section{Rigidity of the algebraic fundamental group}\label{sec:global}

Fix $\alpha\in\Aut(\Gamma_X)$.  Consider a connected finite \'etale
cover $f:Y\to X$ corresponding to an open characteristic subgroup
$H\subseteq\Gamma_X$ and identify $\Gamma_Y$ with $H$.  Write
$D=\Aut_X(Y)$ and assume for now that $g(\Yb)\ge2$.
The characteristic condition identifies $Y^\alpha$ with $Y$ as a
pointed cover.  Transport of characters, with coefficients held
fixed, is given by
\[
 T:\Lambda_Y\xrightarrow{\sim}\Lambda_Y,\qquad
 Tc=c\circ(\alpha|_H)^{-1}.
\]
Call $c$ primitive if $c\notin p\Lambda_Y$.  Its image then contains
a topological generator of $\Z_p(1)$ and is closed, so all $S_n(c)\to Y$
are connected cyclic covers.  Primitivity is preserved by $T$.

\begin{lemma}\label{lem:fiber}
For all $c$ we have $S_n(c)^\alpha\simeq S_n(Tc)$ over $X$.
Suppose that for every primitive $c$ and every $x\in X(C)$ the
implication \eqref{eq:test} holds for $S_n(c)$ at arbitrarily large
$n$ in a fixed parameter at $x$.  Then for every $c\in\Lambda_Y$
and every $x\in X(C)$,
\begin{equation}\label{eq:zeros}
 V_1(c,x)>0\quad\Longrightarrow\quad V_1(Tc,x)>0 .
\end{equation}
\end{lemma}
\begin{proof}
Let $M_n=\mu_{p^n}(C)$, written additively, with $H$ acting
by translation through $c\bmod p^n$.  The geometric fiber over the
base point of $X$ is $\Gamma_X\times^H M_n$, with
$[uh,v]=[u,v+c(h)\bmod p^n]$.  After precomposing the action with
$\alpha^{-1}$, the map $[u,v]\mapsto[\alpha(u),v]$ identifies
this induced set with the one for $Tc$.  This works even if the
torsor is disconnected or the composite cover is not Galois.
For primitive $c$, \eqref{eq:intro} on both sides identifies the
test at every sufficiently large level with \eqref{eq:zeros}.
For nonzero $c$ write $c=p^k c_0$ with $c_0$ primitive, using
freeness of the lattice.  Multiplication by $p^k$ changes neither
zero set, by linearity of $T$ and $\HT_Y$.  For $c=0$ the
implication is automatic.
\end{proof}

\subsection{A single deck transformation}
The implication \eqref{eq:zeros} allows the transported zero to lie
anywhere in the fiber.  We now show how varying the character
removes this ambiguity.

\begin{proposition}\label{prop:deck}
Assume \eqref{eq:zeros} holds for every $c$ and $x$.  There exist
$g\in D$ and $\lambda\in C^\times$ such that
\begin{equation}\label{eq:scalar}
                g^*\omega_{Tc}=\lambda\omega_c
                    \qquad(c\in\Lambda_Y).
\end{equation}
\end{proposition}
\begin{proof}
Each deck transformation extends to $\Yb$ and preserves
$E=\Yb\setminus Y$.
Set $V=\Lambda_Y\otimes_{\Z_p} C$ and extend $T$ and $c\mapsto\omega_c$
by $C$-linearity.  For $g\in D$ consider the bilinear map on $V\times V$
given by
\[
 B_g(c,d)=\omega_c\,g^*\omega_{Td}-\omega_d\,g^*\omega_{Tc}
 \quad\in H^0\bigl(\Yb,(\Omega^1_{\Yb}(E))^{\otimes 2}\bigr).
\]
These products are tensor products of sections of a line bundle.

First take $c,d\in\Lambda_Y$ with $\omega_c,\omega_d$ linearly
independent over $C$.  By Lemma~\ref{lem:span} the ratio
$F=\omega_c/\omega_d$ is a nonconstant rational function on $\Yb$.
It defines a surjection $\Yb\to\PP^1_C$.  Avoiding the images of
the finitely many cusps and zeros of $\omega_d$, we can choose,
for infinitely many distinct $b\in\Z_{\ge0}$, points $y_b\in Y(C)$ with
\[
                \omega_d(y_b)\ne0,\qquad F(y_b)=b .
\]
Apply \eqref{eq:zeros} to $c-bd$ over $f(y_b)$.  The differential
$\omega_{Tc}-b\omega_{Td}$ vanishes at some point of this fiber,
hence at $g_b y_b$ for some $g_b\in D$.  A single $g$ occurs
infinitely often.  Then $B_g(c,d)$ vanishes at infinitely many
distinct $y_b$, so it is zero.  This argument also covers a
simultaneous zero of the two transported differentials.

We give the finite union argument on the lattice.  For any finite
family of nonzero additive maps on an abelian group with torsion-free
targets, some element avoids all their kernels.  Indeed, suppose $v$
already avoids the first few kernels and $w$ avoids the next one.
On the line $v+nw$, $n\ge0$, each of these maps vanishes for at most
one $n$, since two zeros would force the map to kill both $w$ and $v$.
This proves the assertion by induction.  The same assertion holds
for biadditive maps.  First choose the first argument so that each
resulting additive map in the second argument is nonzero, using
torsion-freeness of the groups of additive maps.  Then choose the
second argument.

Choose two linear forms on $W_Y$ whose determinant $\Delta(c,d)$
on $(\omega_c,\omega_d)$ is nonzero for at least one pair.
This is possible by Lemma~\ref{lem:span} and the genus hypothesis.
If every $B_g$ were nonzero as a map, one could choose a lattice
pair avoiding the zeros of $\Delta$ and every $B_g$, contradicting
the argument with $F$.  Thus $B_g$ vanishes on all lattice pairs
for one $g$, hence on $V\times V$ by bilinearity.

Choose $d$ with $\omega_d\ne0$ and put $R=g^*\omega_{Td}/\omega_d$
in $C(\Yb)$.  The identity $B_g=0$ gives $g^*\omega_{Tc}=R\omega_c$
for all $c$.  By functoriality $g^*$ preserves $W_Y$, so invertibility
of $T$ gives $RW_Y=W_Y$.  Multiplication by $R$ on this nonzero
finite-dimensional space has an eigenvector $\eta\ne0$ over $C$.
Cancelling $\eta$ in $R\eta=\lambda\eta$ proves that
$R=\lambda\in C^\times$.
\end{proof}

\subsection{Descent to finite quotients}
For clarity we give the action conventions.  Use a left
$\Gamma_X$-action on geometric fibers.  The isomorphism
$\Gamma_X/H\to D$ sends $\gamma H$ to the map $d_\gamma$
acting on the fiber by $uH\mapsto u\gamma^{-1}H$.
Write $\beta(d_\gamma)=d_{\alpha(\gamma)}$ and
$\rho(e)=(e^{-1})^*$ on characters and on differentials.
Pullback to the sheet $\gamma H$ gives
\[
  (\rho(d_\gamma)c)(h)=c(\gamma^{-1}h\gamma),\qquad
  T\rho(e)=\rho(\beta(e))T.
\]
In particular these formulas are independent of the chosen lift
of $\gamma H$ because characters are invariant under inner
automorphisms of $H$.

Suppose \eqref{eq:zeros} holds for all $c,x$.  By
Proposition~\ref{prop:deck}, $\omega_{Tc}=\lambda\rho(g)\omega_c$.
Applying this to $\rho(e)c$ and using the preceding identities gives
\[
 \rho(\beta(e))\rho(g)\omega_c=\rho(g)\rho(e)\omega_c
 \qquad(e\in D,\ c\in\Lambda_Y).
\]
Here the functoriality of $\HT$ is used for the algebraic deck
transformations only.  We have made no assumption that $\alpha$
preserves a Hodge--Tate filtration.

By Lemma~\ref{lem:span} this identity holds on
$H^0(\Yb,\Omega^1_{\Yb})$.  The action there is faithful.  Indeed,
if $e\ne1$, invariant regular differentials descend to the smooth
quotient $\Yb/\langle e\rangle$.  At a branch point of index $a$,
in coordinates with quotient map $u\mapsto u^a$, an invariant
differential has the form $u^{a-1}b(u^a)\,\dd u$, which descends
since the characteristic is zero.  Riemann--Hurwitz gives strictly
smaller genus for this quotient.  We conclude
$\beta(e)=geg^{-1}$ for all $e$.  Thus the quotient action is inner.

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
There exists a connected finite \'etale cover of $X$ whose smooth
compactification has genus at least two.  If $g(\Xb)\ge2$, take the
identity.  In genus zero choose three punctures as $0,1,\infty$.
The equations $u^4=t$ and $v^4=1-t$ define, on restriction to $X$,
an open subset of a smooth Fermat quartic.  Its genus is three.
In genus one there is a puncture.  Use the characteristic-zero
presentation with relation $[a,b]c_1\cdots c_s=1$ and send $a,b$
to $(12),(23)$ in $S_3$, $c_1$ to the inverse commutator, and the
other $c_i$ to $1$.  The resulting connected Galois cover has
degree six with inertia of order three at the first puncture only.
Riemann--Hurwitz gives genus three.

The group $\Gamma_X$ is topologically finitely generated, hence has
only finitely many open subgroups of bounded index.  Intersecting
them shows that open characteristic subgroups are cofinal.  We can
require them also to lie in the subgroup for the cover just chosen.
The genus condition persists under further finite covers by
Riemann--Hurwitz.  By cofinality we may restrict to the given family of covers
dominating this one.  If $\alpha$ were inner on all the resulting
quotients, the closed sets
\[
 \{\gamma\in\Gamma_X:\alpha(u)\equiv\gamma u\gamma^{-1}
                       \pmod H\text{ for all }u\in\Gamma_X\}
\]
would be nonempty and have the finite intersection property by
common refinement.  Compactness would make $\alpha$ inner.
Choose $H$ from this family with non-inner action on $\Gamma_X/H$.

For this $Y$, \eqref{eq:zeros} must fail.  Dividing a witnessing
character by its maximal power of $p$ as in Lemma~\ref{lem:fiber}
gives a primitive $c$ and a center $x$ with
\[
                    V_1(c,x)\ge1,\qquad V_1(Tc,x)=0 .
\]
Take $S_n=S_n(c)$.  These covers form a tower under the natural
transition maps.  Apply \eqref{eq:count} at $(m,\delta)=(1,2/3)$
to $c$ and $Tc$, and use $S_n^\alpha\simeq S_n(Tc)$.
This proves \eqref{eq:gap} for any fixed choice of parameter.
\end{proof}

\begin{remark}[The endpoint radius]\label{rem:endpoint}
For the same tower one can improve the second bound to $O(p^{n/2})$
by using radii $r_n=a p^{-n/2}$ with a sufficiently small fixed
$a\in|C^\times|$.  On a sheet through a zero, $\norm{\log u}_r\le M r^2$
for all small $r$.  Choose $a$ so that $Ma^2<p^{-1/(p-1)}$ on
each such sheet.  Then $\norm{p^{-n}\log u}_{r_n}$ lies in the exponential
disk for all large $n$.  On every transported sheet $j=1$, and the
derivative estimate gives $p^{k_n}\le |a_1|^{-1}r_n^{-1}$.
The fixed factor $a$ matters at this endpoint.
\end{remark}

\begin{corollary}[A pencil of separating towers]\label{cor:pencil}
For $Y$ as chosen in the proof of Theorem~\ref{thm:rigidity} there
are $c,d\in\Lambda_Y$, independent modulo $p$, such that for all
but finitely many $b\in\Z_p$ the tower of $c-bd$ satisfies
\eqref{eq:gap} at some center $x_b$.  One can require a simple zero
of $\omega_{c-bd}$ above $x_b$.
\end{corollary}
\begin{proof}
No $B_g$ vanishes identically, since the scalar and descent arguments
would then give an inner quotient action.  Choose $c,d$ with
$\Delta(c,d)\ne0$ and $B_g(c,d)\ne0$ for every $g$, as in
Proposition~\ref{prop:deck}.  We can impose independence modulo $p$ as well.  Indeed, every fixed residue class of pairs is Zariski dense
in $V\times V$, by taking coordinates in a lattice basis and using
the infinitude of each coset of $p\Z_p$ one variable at a time.

Exclude the branch values of $F=\omega_c/\omega_d$ and the images
under $F$ of the cusps and zeros of $\omega_d$ and all $B_g(c,d)$.
For any remaining $b\in\Z_p$, take $y$ over $b$ under $F$ and put
$x_b=f(y)$.  Then $\omega_{c-bd}=(F-b)\omega_d$ has a simple zero at
$y$.  A zero of $\omega_{T(c-bd)}$ above $x_b$ would be at $gy$
for some $g$, forcing $B_g(c,d)(y)=0$.  Thus \eqref{eq:count} gives
the asserted bounds.  Independence modulo $p$ makes $c-bd$ primitive.
\end{proof}

\section{The thrice-punctured line}\label{sec:gt}

Return to $U=\tripod$ with coordinate $t$.  For $a\in U(\Qb)$
put $U_a=U\setminus\{a\}$, where we use the standard model over
$\Qb$ to specify the algebraic points.  For $V=U$ or $U_a$ write
$\Pi_V=\pi_1^{\temp}(V^{\an})$.  This group classifies coverings
that become topological coverings after finite \'etale base change.
Its profinite completion is $\Gamma_V$.  All base point changes
below are understood up to conjugacy.

\subsection{Decomposition groups}
Let $\xi\in V^{\an}$ be of type~$2$.  Set $L=\HH(\xi)$ and choose
a geometric point above $\xi$ with values in a completed algebraic
closure of $L$.  The action of $G_L=\Gal(L^{\mathrm{sep}}/L)$ on
the corresponding fiber functor gives a conjugacy class of subgroups
\[
             [D_V(\xi)]=[\im(G_L\longrightarrow\Pi_V)].
\]
The action is continuous since the stabilizer of any point in such
a geometric fiber is open in $G_L$.

\begin{lemma}\label{lem:decomp}
For $V=U,U_a$ the map $\xi\mapsto[D_V(\xi)]$ on type~$2$ points
is injective, with image preserved by every automorphism of $\Pi_V$.
For the map $q_a:\Pi_{U_a}\to\Pi_U$ induced by the open immersion
and every type~$2$ point $\xi$, one has
\begin{equation}\label{eq:fill}
        [q_a(D_{U_a}(\xi))]=[D_U(\xi)] .
\end{equation}
For any finite \'etale cover $S\to V$, with geometric fiber
$S_{\bar b}$ at the chosen base point,
\begin{equation}\label{eq:orbits}
          N_S(\xi)=\#(D_V(\xi)\backslash S_{\bar b}).
\end{equation}
\end{lemma}

\begin{proof}
We specify the use of Lepage's results.  The subgroup defined above
is the stabilizer of the corresponding lift to the universal
pro-tempered cover, as in \cite[\S4, before Definition 4.2]{L2}.
For clarity, take the system in \cite[\S3.1]{L} formed by the
universal topological covers $Z^\infty$ of pointed connected finite
Galois covers $Z\to V$.  Choose a compatible lift of the geometric
point, and let $z^\infty$ and $z$ denote the underlying points at
these two levels.  There is an isomorphism
\[
 \Stab_{\Gal(Z^\infty/V)}(z^\infty)
        \xrightarrow{\ \sim\ }\Stab_{\Gal(Z/V)}(z).
\]
Indeed a lift of a deck transformation fixing $z$ can be uniquely
adjusted to fix $z^\infty$ by simple transitivity on the topological
fiber.  At the finite level the stabilizer is the image of $G_L$,
since $G_L$ acts transitively on the embeddings of $\HH(z)$ into
the chosen algebraic closure.  Topological coverings leave the
completed residue field unchanged.  Thus the compact image of $G_L$
in the inverse limit projects onto every one of these stabilizers.
Taking a common refinement for any finite set of levels proves the
asserted equality of subgroups.

Both marked curves descend to a finite extension of $\Q_p$.  We
work with their base change to $C$.  They satisfy resolution of
nonsingularities in the sense of \cite[\S2, p.~874]{L}.
Every type~$2$ point is the image of a vertex of the stable model
of some finite \'etale cover.  For $U_a$, restricting a witnessing
cover of $U$ adds markings and retains the old stable vertices.
Passing to a Galois cover dominating
it makes every lift at that level a vertex.  By
\cite[Proposition 3.5]{L}, distinct such vertices in the universal
tower have noncommensurable stabilizers.  If two stabilizers are
conjugate, we can first translate one lift and then apply this
assertion to obtain equality of the underlying points.

For preservation, apply \cite[Theorem 3.10]{L} separately to each
marked curve.  The equivariant homeomorphism on the compactified
universal tower carries stabilizers to stabilizers and descends
to the compactified base.  On the Berkovich projective line the
branch points are exactly the type~$2$ points.  Equivalently one
may use the group-theoretic recognition of the vertex stabilizers
in \cite[\S3.2, after Corollary 3.6]{L}.

The open immersion leaves $L$ unchanged at $\xi$.  Restricting
the fiber functor to covers pulled back from $U$ composes its
$G_L$-action with $q_a$, proving \eqref{eq:fill}.  Finally,
the $G_L$-orbits on a finite geometric fiber are exactly the
field factors of the finite \'etale $L$-algebra, giving
\eqref{eq:orbits}.
\end{proof}

\subsection{Adding one algebraic point}
The following input includes the compatibility that will be needed
from the construction of the retraction.

\begin{proposition}[Tsujimura]\label{prop:tsu}
There is a homomorphism $\theta:\GTt\to\Gp$ restricting to the identity
on $\Gp$.  For $\sigma\in\ker\theta$, choose a representative
$\alpha\in\Aut(\Pi_U)$ of $\sigma$.  For every $a\in U(\Qb)$ there
exists $\alpha_a\in\Aut(\Pi_{U_a})$ with
\begin{equation}\label{eq:lift}
                  q_a\alpha_a=\alpha q_a
       \qquad\text{up to inner automorphism of the target.}
\end{equation}
\end{proposition}

\begin{proof}[Explanation of the input]
The retraction is \cite[Corollary 2.4]{T}.  Its action on the
algebraic numbers is the one constructed in
\cite[Corollary 2.3]{T}.  More precisely, take a Belyi diagram
representing the marked point $a$ in that construction.  The tempered
diagram in the proof of Corollary~2.3 (p.~30 of the author's version)
gives an outer isomorphism from $\Pi_{U_a}$ to
$\Pi_{U_{\theta(\sigma)(a)}}$ over the outer automorphism $\sigma$
of $\Pi_U$.  The two vertical maps are induced by filling the marked
points.  Since $\theta(\sigma)(a)=a$, this is \eqref{eq:lift}.
See also \cite[proof of Theorem 3.16, p.~95]{R} for the version with
a finite set of marked points.  We use the diagram for each $a$
individually.
\end{proof}

\begin{lemma}\label{lem:fixed}
For $\sigma$ and $\alpha$ as in Proposition~\ref{prop:tsu}, the automorphism
$\alpha$ fixes every conjugacy class $[D_U(\xi)]$ with $\xi$ of
type~$2$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:decomp}, $\alpha$ and $\alpha_a$ induce permutations
$h$ and $h_a$ of the type~$2$ points.  Removing a classical point
does not change this set.  Equations \eqref{eq:fill} and
\eqref{eq:lift} give
\[
 \begin{aligned}
 \big[D_U(h_a(\xi))\big]
   &=[q_a\alpha_a(D_{U_a}(\xi))]\\
   &=[\alpha(D_U(\xi))]=[D_U(h(\xi))].
 \end{aligned}
\]
Injectivity in Lemma~\ref{lem:decomp} implies $h_a(\xi)=h(\xi)$.
This proves the required compatibility with filling a point
directly on decomposition groups.

Fix a prime $\ell\ne p$.  An automorphism of the tempered group
preserves the set of conjugacy classes of cuspidal inertia groups
\cite[Corollary 3.11]{M}, as used in \cite[proof of Theorem 2.2]{T}.
Of the four cusps on $U_a$, only $a$ has inertia killed by $q_a$.
The other three map to distinct cusp classes, fixed individually
by $\sigma\in\GT$ after profinite completion.  Hence $\alpha_a$
preserves each of the four inertia lines on the maximal elementary
abelian $\ell$-quotient of $\Gamma_{U_a}$.  Choosing compatible
generators gives the unique relation
$e_0+e_1+e_\infty+e_a=0$ in this three-dimensional space.
A linear automorphism preserving the four lines has equal scalars
on them, by this relation.  In particular $\alpha_a$ preserves
the kernel of the Kummer character
$\kappa_\ell(t-a):\Pi_{U_a}\to\mu_\ell(C)$.

Write a type~$2$ point as the Gauss point $b_{c,r}$ of the closed
disk $B(c,r)$ with $r\in |C^\times|$.  We claim
\begin{equation}\label{eq:disk}
 \left.\kappa_\ell(t-a)\right|_{D_{U_a}(b_{c,r})}\ne0
                  \quad\Longleftrightarrow\quad |c-a|\le r.
\end{equation}
If $|c-a|>r$, then $u=(t-a)/(c-a)$ satisfies $|u-1|<1$.
Since $|\ell|=1$, Hensel's lemma at $1$ gives an $\ell$-th root
of $u$, and $c-a$ has a root in $C$.  If $|c-a|\le r$,
recenter at $a$ and choose $d\in C^\times$ with $|d|=r$.
The reduction of the norm-one element $(t-a)/d$ is the coordinate
$u$ of the residue field $\overline{\F}_p(u)$, which has order one
at $u=0$ and cannot be an $\ell$-th power.  Since $d$ is an
$\ell$-th power, $t-a$ has no such root in $\HH(b_{c,r})$.
This proves \eqref{eq:disk} by the definition of the decomposition
group.

For every algebraic $a$ the disk test has the same outcome at $\xi$
and at $h_a(\xi)=h(\xi)$.  Thus the disks of $\xi$ and $h(\xi)$
have the same intersection with $\Qb\setminus\{0,1\}$.  The set
of test points is dense in $C$, by approximation of simple roots
of polynomials over $\Q_p$ by roots of polynomials over $\Q$.
Closed disks of positive radius are also open in $C$, so the two
disks are equal.  This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gt}]
Choose $\sigma\in\ker\theta$ and a tempered representative $\alpha$
as in Proposition~\ref{prop:tsu}.  Let $\widehat\alpha$ be the automorphism
of $\Gamma_U$ induced by $\alpha$.  For every finite \'etale
$S\to U$, Lemmas~\ref{lem:decomp} and~\ref{lem:fixed} give
\[
 N_{S^{\widehat\alpha}}(\xi)
 =\#\bigl(\alpha^{-1}(D_U(\xi))\backslash S_{\bar b}\bigr)
 =N_S(\xi)
\]
at every type~$2$ point.  By Theorem~\ref{thm:rigidity},
$\widehat\alpha$ is inner.  Since $\sigma$ belongs to a subgroup
of $\Out(\Gamma_U)$, it is trivial.  The retraction $\theta$ is
therefore injective, and \eqref{eq:inclusions} gives both assertions.
\end{proof}

\begin{remark}\label{rem:tripod}
For the application to $U$, one can work entirely with regular
differentials on the compactification and a single Kummer class
on the base.  In the notation of Section~\ref{sec:global}, take
$X=U$, $c_0=f^*\kappa(t)$ and $\eta=f^*(\dlog t)$.
Preservation of cusp inertia on $U$ gives $Tc_0=\lambda c_0$ with
$\lambda\in\Z_p^\times$.  It also implies that $T$ preserves
$H^1_{\et}(\Yb,\Z_p(1))$ since the inertia subgroups upstairs are
intersections of $H$ with conjugates of inertia subgroups downstairs.
For a class $c$ in this submodule, $\omega_c$ is regular on $\Yb$.
The form $\eta$ has no zero on $Y$ and has a simple pole above zero.
Hence $F_c=\omega_c/\eta$ is nonconstant whenever $\omega_c\ne0$.

Under the equal-count hypothesis, apply \eqref{eq:zeros} to $c-bc_0$ for $b\in\Z_p$.  Any value
$F_c(y)=b$ yields $F_{Tc}(gy)=\lambda b$ for some $g\in D$.
Using infinitely many $b$ as in Proposition~\ref{prop:deck} gives
$g^*\omega_{Tc}=\lambda\omega_c$ for some $g$ depending on $c$.
If $\omega_c=0$, taking $b=0$ gives a zero of $\omega_{Tc}$
in every fiber, hence $\omega_{Tc}=0$.
For fixed $g$ the identity is linear in $c$ over $\Q_p$ after
extending scalars.  Clearing denominators shows that the resulting
finitely many linear subspaces cover $H^1_{\et}(\Yb,\Q_p(1))$.
One of them is the entire space.  This recovers exactly the identity
on regular differentials used in Section~\ref{sec:global}, without
the pole estimate of Lemma~\ref{lem:span}.
\end{remark}

\section*{Scope of the Lean companion}
All names below are in the namespace \texttt{\small Berkovich}.
Given the root actions, the coefficient identity $u'=uh$ and
local analytic bounds, \texttt{\small LogOrder.Fiber.local\_count} proves
the limit and integer extraction.  The estimate for the remainder in
Proposition~\ref{prop:count} is \texttt{\small Threshold.remainder}.
The induced-set calculation of Lemma~\ref{lem:fiber} is checked
separately in \texttt{\small Induced.transport\_equivariant}.

Under the hypotheses on quotients and the data in
\texttt{\small Rigidity.ConnectedModel}, the theorem
\texttt{\small Rigidity.separation} gives the two bounds in
Theorem~\ref{thm:rigidity}.  Its bound for the second count is
$d\,p^{\lfloor(2n+C_0)/3\rfloor}$ for fixed integers $d,C_0$.
The proof of \texttt{\small conditional\_retraction} uses the equal-count
criterion through \texttt{\small Rigidity.inner\_of\_counts}.
The independent lemma \texttt{\small Marking.eq\_of\_le\_conjugate}
proves the assertion about nested conjugate closed subgroups in any
compact topological group.

The project leaves the geometric realizations as hypotheses.  These
include the Hodge--Tate comparison, the local analytic estimates,
the characteristic covers with their faithful actions and the
tempered lifting diagrams.  It does not construct the arithmetic
groups or verify the cited global formalization.  Remark~\ref{rem:endpoint}
and Corollary~\ref{cor:pencil} are outside its scope.

\section*{Methodology}
OpenAI's ChatGPT (Codex) developed the arguments, searched the
literature, drafted the manuscript and wrote the Lean companion.
The formal checks concern the implications specified above.

\end{document}